\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}
\newcommand{\Ecap}{\mathcal E}

\newcommand{\F}{\mathcal F}
\newcommand{\dd}{\mathrm d}
\newcommand{\diag}{\operatorname{diag}}

\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\Ima}{\operatorname{Im}}
\newcommand{\one}{\mathbf 1}

\title{Exact null-stress indistinguishability of local Gaussian mode entanglement at fixed Minkowski mean energy}
\author{\parbox[t][48pt][t]{0.92\textwidth}{\centering
  Lin Tao\\{\small Independent Researcher, Shanghai, China}\\
  {\small \href{mailto:teller.lin@outlook.com}{teller.lin@outlook.com}}\\
  {\small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
}}
  \hypersetup{pdfauthor={Lin Tao}}

\date{}
\hypersetup{pdftitle={Exact null-stress indistinguishability of local Gaussian mode entanglement at fixed Minkowski mean energy}}
\begin{document}
\maketitle
\begin{abstract}
Can local stress fluctuations determine whether two specified field modes are entangled? For the massive Klein--Gordon field in four-dimensional Minkowski spacetime, we construct two centered normal Gaussian Hadamard states at any prescribed positive mean energy. Both agree with the vacuum on the null-derivative Weyl algebra of two fixed windows in opposite wedges. Consequently four canonical null-stress means and all ten symmetrized second moments agree exactly. Two compact canonical modes have identical individual marginals in the two states, and global particle parity has the same law. Yet their joint state is separable with a strict positive partial transpose margin in one case and has a negative partial transpose in the other. We control the energy of the preserved complement and all Fourier tails when selecting a finite carrier for each energy. A local even binary measurement at each station gives a sign-product probability gap bounded below by a constant times the cube of the energy-to-mass ratio at low energy. This bound concerns the constructed pair and implies no universal entanglement test.
\end{abstract}
\noindent\textbf{Keywords:} Klein--Gordon field; Gaussian entanglement; null stress; Hadamard states; local modes.

\section{Question and fixed measurement geometry}
The stress noise of a Gaussian free field is built from derivatives of its two-point function \cite{PhillipsHu}. Finite localized canonical modes, on the other hand, need not represent the entanglement of the corresponding spacetime regions. In particular, the analysis of Agull\'o et al.~\cite{Agullo2023} distinguishes individual local-mode vacuum entanglement from regional entanglement and discusses opposite-wedge Rindler modes. Here the question is different: can the same finite null-stress data and the same true field mean energy be realized by two different normal states with different entanglement of a specified pair of genuinely local modes, even when both local mode marginals are fixed?

We use units $\hbar=c=1$, signature $(+---)$, and the massive real field with
\begin{equation}
 \mathsf P=\partial_t^2-\Delta+m^2,\quad m>0,\qquad
 K=\sqrt{-\Delta+m^2},\quad H=\dd\Gamma(K),\quad H\Omega=0.
 \label{eq:model}
\end{equation}
The energy is vacuum-subtracted Minkowski energy, not a Rindler Hamiltonian. The only stress component considered is $T_{++}=:(D_+\phi)^2:$, $D_+=\partial_t+\partial_x$, with vacuum normal ordering and the canonical (unimproved) stress tensor.

Let $i\in\{R,L\}$, $s_R=1$, $s_L=-1$. The wedges are $W_R=\{x>|t|\}$ and $W_L=\{x<-|t|\}$, with future-oriented coordinates $t=r\sinh\eta$, $x=s_i r\cosh\eta$. Fix
\begin{equation}
 \rho_R=m^{-1},\quad \rho_L=(2m)^{-1},\quad
 \eta_R=0,\quad \eta_L=\log 2. \label{eq:geometry}
\end{equation}
The finite Born-rigid tubes satisfy $|\eta-\eta_i|<3/4$, $|r/\rho_i-1|<3/4$, and $|y|,|z|<3\rho_i/4$. Their central clocks have proper time $\rho_i\eta$ and acceleration $1/\rho_i$. Use the inverse longitudinal boost of rapidity $s_i\eta_i$ to obtain rest coordinates $(t',x',y,z)$, and write
\[
 q_0=t'/\rho_i,\quad q_1=(x'-s_i\rho_i)/\rho_i,\quad
 q_2=y/\rho_i,\quad q_3=z/\rho_i,\quad
 \mu_i=m\rho_i,\quad \mathbf q=(q_1,q_2,q_3).
\]
The inner diamonds $D_i=\{|q_0|+|\mathbf q|<1/4\}$ lie strictly inside the respective tubes. They are spacelike separated; no limit to a horizon or point trajectory is taken.

Set $h=1/32$ and introduce smooth functions
\begin{equation}
 b(v)=\begin{cases}e^{-1/(1-v^2)},& |v|<1,\\0,&|v|\ge1,\end{cases}\qquad
 S(v)=\begin{cases}0,&v\le0,\\
 \dfrac{e^{-1/v}}{e^{-1/v}+e^{-1/(1-v)}},&0<v<1,\\1,&v\ge1.\end{cases}
 \label{eq:bumps}
\end{equation}
There are four fixed real stress smears, $i=R,L$, $j=\pm1$,
\begin{equation}
 g_{i,j}(X)=b((q_0-2jh)/h)\prod_{a=1}^3 b(q_a/h),\qquad
 S_{i,j}=\int g_{i,j}(X) T_{++}(X)\,\dd^4X.
 \label{eq:stress}
\end{equation}
For indices $a,b$ in this four-element list, the baseline consists of all four $M_a=\omega(S_a)$ and all ten $M_{ab}=\omega(S_aS_b+S_bS_a)/2$, including the cross-wedge entries. The shapes, coordinates, and derivative in \eqref{eq:stress} do not change with the prescribed energy. We choose the additional canonical labels within the same diamonds and within the fixed temporal interval $|q_0|\le h$.

We use $W(f)=e^{i\phi(f)}$ and normalize the real symmetric covariance $V$ by $\omega(W(f))=\exp[-V(E_cf,E_cf)/2]$ for centered Gaussian states, with $E_c$ the retarded-minus-advanced propagator. A canonical oscillator has vacuum variance $1/2$ per quadrature. ``PPT'' and ``NPT'' always refer to the density on the chosen two-mode CCR subsystem, not a partial transpose of a wedge algebra.

\begin{theorem}[Finite-window non-identifiability]\label{thm:main}
For the fixed model and four smears \eqref{eq:model}--\eqref{eq:stress}, and for every specified $\Ecap>0$, there exist real $C_c^\infty(D_i)$ labels $j_{u_i},j_{v_i}$ in $|q_0|\le h$ defining two mutually commuting canonical pairs $(Q_i,P_i)$, and two centered Gaussian Hadamard states $\omega_{\rm P},\omega_{\rm N}$ normal in the same vacuum Fock representation, with the following properties.
\begin{enumerate}
 \item Both states restrict to the vacuum on the Weyl algebra generated by null derivatives in the open windows $O_R\cup O_L$ defined below. All four $M_a$ and all ten $M_{ab}$ equal their vacuum values in both states, exactly.
 \item $\omega_{\rm P}(H)=\omega_{\rm N}(H)=\Ecap$. Both states are invariant under field sign reversal, with identical global particle-parity probabilities.
 \item The complete centered Gaussian marginal of each specified local mode is identical between states. The joint two-mode density in $\omega_{\rm P}$ is strictly PPT and separable, while that in $\omega_{\rm N}$ is strictly NPT.
 \item A single preselected binary sign-product record from two bounded, local, parity-even Weyl effects has a strictly positive probability gap, given in \eqref{eq:gap} below.
\end{enumerate}
The carrier of the canonical labels may depend on $\Ecap$ and is finite and common to the two hypotheses; it is fixed before data taking. The theorem does not require a common carrier for a family of caps tending to zero. At $\Ecap=0$ no such pair exists because the only normal state of zero mean energy is the vacuum.
\end{theorem}

\section{Compact canonical directions invisible to null stress}
Let $\mathcal K$ be the real space of smooth solutions of $\mathsf Pz=0$ with compact smooth Cauchy data. Its conserved symplectic form is
\begin{equation}
 \sigma(z,w)=\int_{t=0}(z\partial_t w-w\partial_t z)\,\dd^3x.
 \label{eq:sympl}
\end{equation}
Use the transverse profiles
\begin{equation}
 \psi_R(\mu,v)=\cosh(\mu v),\qquad \psi_L(\mu,v)=\sinh(\mu v)/\mu.
 \label{eq:psi}
\end{equation}
Define $r_0=5/32$, $r_1=3/16$ and
\begin{equation}
 \chi_*(\mathbf q)=S\!\left(\frac{r_1^2-|\mathbf q|^2}{r_1^2-r_0^2}\right),\quad
 F_i(\mathbf q)=\chi_*(\mathbf q)\psi_i(\mu_i,q_2),\qquad
 J_i=\int_{\R^3} F_i^2\,\dd^3\mathbf q>0.
 \label{eq:profile}
\end{equation}
For an integer $k\ge2$ to be selected below, define $u_i,v_i$ by their Cauchy data on $t'=0$ in the respective rest chart:
\begin{align}
 u_i&=\frac{F_i\cos(kq_1)}{\rho_i\sqrt{kJ_i}},&
 v_i&=-\frac{F_i\sin(kq_1)}{\rho_i\sqrt{kJ_i}},\nonumber\\
 \partial_{t'}u_i&=-\partial_{x'}u_i,&
 \partial_{t'}v_i&=-\partial_{x'}v_i.
 \label{eq:initial}
\end{align}
These are real, smooth compact data; solve the exact Cauchy problem and boost the solutions to the original Minkowski coordinates. In $O_i=\{|q_0|+|\mathbf q|<r_0\}$ finite propagation and uniqueness give precisely
\begin{equation}
 u_i=\frac{\psi_i(\mu_i,q_2)\cos[k(q_1-q_0)]}{\rho_i\sqrt{kJ_i}},\qquad
 v_i=-\frac{\psi_i(\mu_i,q_2)\sin[k(q_1-q_0)]}{\rho_i\sqrt{kJ_i}}.
 \label{eq:local}
\end{equation}
Indeed the longitudinal and time derivatives in the wave operator cancel, and $\partial_{q_2}^2\psi_i=\mu_i^2\psi_i$. Both null derivatives vanish in $O_i$, including after the longitudinal boost, which rescales $D_+$. The stress supports are strictly within $O_i$ since $(3+\sqrt3)h<r_0$. Each solution and its derivatives vanish identically in the opposite wedge by finite propagation from the initial compact ball in its own half-space, and boost invariance of the wedges. These are not excitations placed entirely outside the stress windows: the exact local profiles are nontrivial there.

Substitution of \eqref{eq:initial} into \eqref{eq:sympl}, first in the rest frame, cancels the derivatives of $F_i$; the integral becomes $\int F_i^2/J_i=1$. Thus
\begin{equation}
 \sigma(u_i,v_i)=1,\qquad
 \sigma(z_R,w_L)=0\quad(z_R\in\{u_R,v_R\},\ w_L\in\{u_L,v_L\}).
 \label{eq:canonical}
\end{equation}
The first pairing is Lorentz invariant; the second follows from disjoint data and derivatives on the common $t=0$ slice. In particular the null-derivative kernel contains a nondegenerate four-dimensional symplectic space, not merely commuting shift directions or elements of the center of the full field algebra.

To obtain actual spacetime test labels, put $\theta(q_0)=S((q_0+h/2)/(h/4))$ and define
\begin{equation}
 j_z=\mathsf P(\theta z),\qquad z=u_i,v_i,\qquad
 E_c=E_{\rm ret}-E_{\rm adv}.
 \label{eq:labels}
\end{equation}
The source is supported in the switch $-h/2\le q_0\le-h/4$, with $|\mathbf q|\le r_1+|q_0|$, hence $|q_0|+|\mathbf q|\le r_1+h=7/32<1/4$. The retarded and advanced solutions of this source are $\theta z$ and $(\theta-1)z$, respectively. Consequently $j_z\in C_c^\infty(D_i)$, $E_cj_z=z$ exactly, and each label lies within the fixed readout time interval. With $[\phi(f),\phi(g)]=i\sigma(E_cf,E_cg)$ (so $\sigma(E_cf,z)=-\int fz$), set
\begin{equation}
 Q_i=\phi(j_{u_i}),\qquad P_i=\phi(j_{v_i}). \label{eq:qp}
\end{equation}
Equation \eqref{eq:canonical} implies $[Q_i,P_j]=i\delta_{ij}$, and all other same-type and cross-station commutators vanish. Here $P_i$ denotes a quadrature, not the wave operator. The labels are genuine compact spacetime smears; the construction assumes no factorization into entire wedge algebras.

\section{Positive normal full-field Gaussian replacement}
Let $L=\operatorname{span}_{\R}\{u_R,v_R,u_L,v_L\}$ and let $L^\sigma$ be its symplectic orthogonal. There is an exact decomposition $\mathcal K=L\oplus L^\sigma$ with projection
\begin{equation}
 \Pi z=\sum_i\bigl[\sigma(z,v_i)u_i-\sigma(z,u_i)v_i\bigr],\qquad T=1-\Pi.
 \label{eq:project}
\end{equation}
Writing time-zero data as $(q_z,p_z)$ (distinct from the dimensionless chart coordinates), use the vacuum one-particle map into $L^2(\R^3)$,
\begin{equation}
 \kappa z=\tfrac1{\sqrt2}(K^{1/2}q_z+iK^{-1/2}p_z),\quad
 2\Ima\langle\kappa z,\kappa w\rangle=\sigma(z,w),\quad
 V_0(z,w)=\Rea\langle\kappa z,\kappa w\rangle.
 \label{eq:kappa}
\end{equation}
The inner product is linear in its second argument; $a(f)$ is antilinear in $f$. The Segal field on solution labels is $a(\kappa z)+a^\dagger(\kappa z)$, with a common one-particle phase convention. All these vectors have finite norms with arbitrary polynomial energy weights, by smooth compact data and $m>0$.

Given any physical centered two-mode covariance $V_*$ with coordinates in the ordered basis $(u_R,v_R,u_L,v_L)$, define the full-field covariance and characteristic function
\begin{equation}
 V(z,w)=V_*(\Pi z,\Pi w)+V_0(Tz,Tw),\qquad
 \omega(W(f))=\exp[-V(E_cf,E_cf)/2].
 \label{eq:replacement}
\end{equation}
The two summands are symplectically orthogonal and satisfy the CCR uncertainty inequality separately. This proves positivity of the Gaussian extension, not just positivity of a real $4\times4$ matrix.

For normality, take the complex subspace
\[\F=\operatorname{span}_{\mathbb C}\{\kappa u_R,\kappa v_R,\kappa u_L,\kappa v_L\},\]
of dimension at most four. Its real symplectic space splits into $\kappa L$ and its symplectic complement within $\F$. Completing a symplectic basis and implementing the change of basis by a finite-dimensional metaplectic unitary on $\Gamma_s(\F)$ is the ordinary finite-mode case of linear bosonic transformations \cite{Shale}. In these canonical coordinates \eqref{eq:replacement} is the tensor product of the chosen two-mode Gaussian density with the vacuum's reduced density on the remaining finite symplectic modes; on $\Gamma_s(\F^\perp)$ it is vacuum. This is a positive trace-class density of trace one in the original Fock space. In particular the old vacuum correlations between $L$ and $L^\sigma$ need not be absent: the replacement removes them, while preserving the entire complement marginal.

The difference $V-V_0$ is a finite sum of products of smooth solutions and their vacuum complex-structure transforms. More explicitly, the coefficients of $\Pi E_cf$ are integrals of $f$ against smooth compact-data solutions, while $V_0(E_cf,z)$ for such a fixed $z$ is smearing against a smooth solution because its mass-shell amplitude is rapidly decreasing with all polynomial weights. Expanding \eqref{eq:replacement} therefore gives a smooth bisolution as the difference of two-point functions. The commutator is unchanged. The state is Hadamard.

\paragraph{Exact full stress matrix.} For every test $f$ supported in $O_R\cup O_L$, integration by parts in $\sigma(E_c(-D_+f),z)$ and \eqref{eq:local} give $E_c(-D_+f)\in L^\sigma$. This holds for all such smears, not just four labels or one wedge at a time. Thus for the full Wightman distributions,
\begin{equation}
 D_+^X D_+^Y W_\omega(X,Y)=D_+^X D_+^Y W_0(X,Y)
 \quad\text{on }(O_R\cup O_L)^2.
 \label{eq:derivative}
\end{equation}
Indeed the expectation of every $W(-D_+f)$ in these windows is unchanged. The Weyl relations reduce any finite product to one such Weyl operator times a state-independent phase. Linearity and norm continuity then give agreement on the generated algebra. The Wick squares are unbounded, so we check their moments separately.
In particular the common complement retains the same- and opposite-wedge vacuum cross contractions. Vacuum normal ordering and Wick's rule now give
\begin{align}
 M_a^\omega&=0,\nonumber\\
 M_{ab}^\omega&=M_{ab}^0=2\Rea\iint g_a(X)g_b(Y)
 [D_+^X D_+^Y W_0(X,Y)]^2\,\dd^4X\,\dd^4Y.
 \label{eq:stressmoments}
\end{align}
The square is the Wightman Wick contraction as a distribution, not a pointwise square of a real principal-value kernel. The compact spacetime test has rapid Fourier decay in the sum of positive energies, which dominates the polynomial factors from the null derivatives in the two-particle creation kernel of a vacuum-smeared Wick square. The resulting vector has finite norm, and mixed entries are finite by Cauchy--Schwarz. Equation \eqref{eq:derivative} gives the same derivative Gaussian moments in the new states, so \eqref{eq:stressmoments} holds for every entry, including the four cross-station entries. Equivalently, the derivative observables belong to the unchanged complement, in the normal representation. No weak convergence or finite-matrix embedding is used to equate the stress values.

\section{The common true energy, including the complement}
Normality alone does not ensure small mean energy. We establish the necessary energy-weighted bounds for the exact compact modes, then choose one finite carrier.

\subsection{Full-frequency estimates}
Write $h_i=\kappa u_i$, $g_i^{(1)}=\kappa v_i$ and
\begin{align}
 a_i&=(h_i-ig_i^{(1)})/\sqrt2,& b_i&=(h_i+ig_i^{(1)})/\sqrt2,\nonumber\\
 A_i&=(Q_i+iP_i)/\sqrt2=a(a_i)+a^\dagger(b_i),\nonumber\\
 \mathcal A_i&=\|K^{1/2}a_i\|^2,& \mathcal B_i&=\|K^{1/2}b_i\|^2.
 \label{eq:ab}
\end{align}
The CCR gives $\|a_i\|^2-\|b_i\|^2=1$ and the intermode CCR. Define $\mathcal A=\sum_i\mathcal A_i$, $\mathcal B=\sum_i\mathcal B_i$.

With a unitary spatial Fourier transform in the dimensionless rest coordinates, write $w_i(\mathbf p)=\sqrt{|\mathbf p|^2+\mu_i^2}$. The complex initial profile $u_i+iv_i$ is proportional to $F_i e^{-ikq_1}$ with time derivative minus its longitudinal derivative. Direct substitution in \eqref{eq:kappa}--\eqref{eq:ab} gives the exact rest-frame energy norms
\begin{align}
 \mathcal B_i^{\rm rest}&=\frac1{4\rho_i kJ_i}\int_{\R^3}(w_i+p_1)^2
       |\widehat F_i(\mathbf p+k\mathbf e_1)|^2\,\dd^3\mathbf p,\nonumber\\
 \mathcal A_i^{\rm rest}&=\frac1{4\rho_i kJ_i}\int_{\R^3}(w_i+p_1)^2
       |\widehat F_i(\mathbf p-k\mathbf e_1)|^2\,\dd^3\mathbf p.
 \label{eq:fourier}
\end{align}
For the first integral set $\mathbf s=\mathbf p+k\mathbf e_1$. On $|\mathbf s|\le k/2$, one has $p_1\le-k/2$ and
\[
 w_i+p_1=\frac{|\mathbf p_\perp|^2+\mu_i^2}{w_i-p_1}
 \le (|\mathbf s|^2+\mu_i^2)/k.
\]
On the \emph{entire} remaining tail $|\mathbf s|>k/2\ge1$, $|\mathbf p|\le3|\mathbf s|$, $\mu_i\le1$ (indeed $\mu_R=1$, $\mu_L=1/2$ by \eqref{eq:geometry}), and $w_i+p_1\le7|\mathbf s|$. The squared tail is consequently bounded by $196|\mathbf s|^4/k^2$. For the other sign, $\mathbf s=\mathbf p-k\mathbf e_1$ gives $w_i+p_1\le3k+2|\mathbf s|$, whose square is at most $18k^2+8|\mathbf s|^2$.

Define compact derivative integrals
\[
 J_{2i}=\int|\nabla F_i|^2,\qquad J_{4i}=\int|\Delta F_i|^2,\qquad
 J_{mi}=\int|(-\Delta+\mu_i^2)F_i|^2,
\]
all in dimensionless rest spatial coordinates. Positive one-particle energy under the actual finite longitudinal boost is bounded by $e^{|\eta_i|}$ times its rest value, pointwise on the mass shell. Plancherel therefore gives in the common Minkowski frame
\begin{equation}
 \mathcal A_i\le\alpha_i k,\qquad \mathcal B_i\le\beta_i k^{-3},\qquad
 \begin{aligned}
 \alpha_i&=\frac{e^{|\eta_i|}(18J_i+8J_{2i})}{4\rho_i J_i},\\
 \beta_i&=\frac{e^{|\eta_i|}(J_{mi}+196J_{4i})}{4\rho_i J_i}.
 \end{aligned}
 \label{eq:bounds}
\end{equation}
The finite carrier improves the creation coefficient in the energy-weighted norm. There is no hard momentum cutoff: all spectral tails of the compact data occur in \eqref{eq:fourier} and the estimate. The rest mass, transverse gradients, unequal spatial scales and relative boosts are retained in the constants.

\subsection{Exact energy decomposition}
For a one-particle vector $f$, split the actual Minkowski annihilator into
\begin{equation}
 C(f)=\sum_i[\langle f,a_i\rangle A_i-\langle f,b_i\rangle A_i^\dagger],\qquad
 B(f)=a(f)-C(f).
 \label{eq:split}
\end{equation}
The commutators $[a(f),A_i^\dagger]=\langle f,a_i\rangle$ and $[a(f),A_i]=\langle f,b_i\rangle$ show that $B(f)$ commutes with both mode operators and their adjoints. Hence it belongs to the complexified complement. In \eqref{eq:replacement} the mixed expectations of $B$ and $C$ vanish because the two summands form a centered product state. The $B^\dagger B$ expectation is its original vacuum value, which uses the exact vector
\[
 B(f)\Omega=-\sum_i\langle f,a_i\rangle b_i+\sum_i\langle f,b_i\rangle a_i.
\]
Choose an orthonormal basis $\{e_\ell\}$ of the one-particle space by taking an orthonormal basis in each spectral subspace of $K$ for $[j,j+1)$, $j=0,1,\ldots$. Its algebraic span is a form core: spectral truncation converges in the form norm, and on each bounded spectral band the form norm is equivalent to the Hilbert norm. Put $f_\ell=K^{1/2}e_\ell$. The Fock energy is the positive form sum $\sum_\ell a^\dagger(f_\ell)a(f_\ell)$, by Parseval on particle sectors and monotone convergence. For these states only the finite one-particle space $\F$ carries nonvacuum occupations and its energy matrix is finite. Thus the exact common complement energy is
\begin{equation}
 E_\perp=\sum_\ell\Big\| -\sum_i\langle f_\ell,a_i\rangle b_i
                          +\sum_i\langle f_\ell,b_i\rangle a_i\Big\|^2.
 \label{eq:eperp}
\end{equation}
It is a finite-rank Hilbert--Schmidt squared norm, independent of the basis. The four-term Cauchy inequality, Parseval, $K\ge m$, and the CCR normalization give
\begin{align}
 E_\perp&\le4\sum_i(\mathcal A_i\|b_i\|^2+\mathcal B_i\|a_i\|^2)\nonumber\\
 &\le4\sum_i\left(\frac{\alpha_i\beta_i}{mk^2}+\frac{\beta_i}{k^3}
                         +\frac{\beta_i^2}{mk^6}\right).
 \label{eq:complementbound}
\end{align}
This is the energy of the preserved complement in the new product state, with respect to the original Minkowski annihilators. Dropping it would not justify the small-cap statement.

Now impose local blocks $\nu I_2$ with $\nu=1/2+n$, $n\ge0$. In the product of these marginals, the energy contribution of $C^\dagger C$ in \eqref{eq:split} is $n\mathcal A+(n+1)\mathcal B$. To see why it remains exactly the same in the presence of arbitrary physical cross-station covariances with those local blocks, expand
\begin{equation}
 C(f)=i\sum_i[\langle f,h_i\rangle P_i-\langle f,g_i^{(1)}\rangle Q_i].
 \label{eq:quadratureenergy}
\end{equation}
Cross-station quadratures commute, so their expectations are real. Their coefficients after the energy sum are real parts of energy-weighted one-particle overlaps. For real solutions $z,w$, expanding \eqref{eq:kappa} and integrating by parts gives
\begin{equation}
 \Rea\langle\kappa z,K\kappa w\rangle=\tfrac12\int_{t=0}
 (p_zp_w+\nabla q_z\cdot\nabla q_w+m^2q_zq_w)\,\dd^3x.
 \label{eq:crossenergy}
\end{equation}
All right-left terms vanish exactly by the disjoint compact Cauchy supports on the same Minkowski slice. No imaginary overlap contributes to the real cross-station expectations. Thus for every physical centered $V_*$ with these two local blocks the full energy is
\begin{equation}
 E(n)=E_\perp+\mathcal B+n(\mathcal A+\mathcal B).
 \label{eq:energy}
\end{equation}
Both the complement term and the single-station terms are common, without requiring equality of the full energy distributions.

\subsection{A finite design for each prescribed positive cap}
Choose an integer $k\ge2$ satisfying
\begin{equation}
 L(k):=4\sum_i\left(\frac{\alpha_i\beta_i}{mk^2}+\frac{\beta_i}{k^3}
                         +\frac{\beta_i^2}{mk^6}\right)
       +\sum_i\frac{\beta_i}{k^3}<\Ecap/2.
 \label{eq:carrier}
\end{equation}
The smallest such integer, or a finite doubling search, is a design rule since $L(k)\to0$. All four labels are now fixed; no limit is taken in the stress equality. Set
\begin{equation}
 n=\frac{\Ecap-E_\perp-\mathcal B}{\mathcal A+\mathcal B}>0,\qquad
 n>n_*:=\frac{\Ecap}{2\sum_i(\alpha_i k+\beta_i/k^3)}>0,\qquad
 \nu=\tfrac12+n.
 \label{eq:occupation}
\end{equation}
The denominator is positive by $K\ge m$ and the CCR. The bounds ensure strict slack before the occupation is introduced; \eqref{eq:energy} then gives the exact common energy $E(n)=\Ecap$. Neither a hard energy cutoff on the field nor a uniform bandwidth or preparation-work bound has been imposed.

\section{Opposite PPT classes at the same energy and parity law}
Use the strictly positive occupation in \eqref{eq:occupation} to set
\begin{align}
 D_l&=\nu^2/2-1/16,& D_h&=(\nu-1/4)^2,& D&=(D_l+D_h)/2,\nonumber\\
 c&=\sqrt{\nu^2-\sqrt D},& d&=\sqrt{\nu^2-D/\nu^2}.
 \label{eq:parameters}
\end{align}
The two candidate covariances, in the order $(Q_R,P_R,Q_L,P_L)$, are
\begin{equation}
 V_{\rm P}=\begin{pmatrix}\nu I_2&\diag(d,0)\\\diag(d,0)&\nu I_2\end{pmatrix},\qquad
 V_{\rm N}=\begin{pmatrix}\nu I_2&\diag(c,-c)\\\diag(c,-c)&\nu I_2\end{pmatrix}.
 \label{eq:matrices}
\end{equation}
Both local blocks coincide, and both determinants are $D$. The identities
\begin{align*}
 D_h-D_l&=n^2/2, & D_l-1/16&=n(n+1)/2,\\
 \nu^4-D_h&=n^2(2n^2+4n+1)/2,& D-D_l&=D_h-D=n^2/4
\end{align*}
show $1/16<D_l<D<D_h<\nu^4$, so both radicals in \eqref{eq:parameters} are real and positive.

We use the standard Gaussian partial-transpose criterion with uncertainty threshold $1/2$ \cite{Simon,WernerWolf}. The canonical sum and difference quadratures $(Q_R\pm Q_L)/\sqrt2$, $(P_R\pm P_L)/\sqrt2$ diagonalize the two matrices into one-mode blocks. The physical symplectic eigenvalues of $V_{\rm P}$ are $\sqrt{\nu(\nu+d)}$ and $\sqrt{\nu(\nu-d)}$. Partial transposition in the left mode sends $P_L$ to $-P_L$ and leaves this covariance invariant. Since
\[
 (\nu-1/(4\nu))^2-d^2=(D-D_l)/\nu^2=n^2/(4\nu^2)>0,
\]
its smaller symplectic eigenvalue is strictly above $1/2$. The exact PPT margin is
\begin{equation}
 \epsilon_{\rm P}=\sqrt{\nu(\nu-d)}-\tfrac12
 =\frac{n^2}{4\nu(\nu-1/(4\nu)+d)(\sqrt{\nu(\nu-d)}+1/2)}>0.
 \label{eq:ppt}
\end{equation}
There is also a direct separable realization. Take two independent one-mode states with covariance $\diag(\nu-d,\nu)$, physical by the strict inequality above. Shift both position quadratures by the same centered classical Gaussian variable of variance $d$. Averaging these product states gives exactly $V_{\rm P}$, including its Gaussian characteristic function.

The two physical symplectic eigenvalues of $V_{\rm N}$ are both $\sqrt{\nu^2-c^2}=D^{1/4}>1/2$. Its partial transpose has cross block $\diag(c,c)$ and symplectic eigenvalues $\nu+c$ and $\nu-c$. Since $D<D_h$, $c>n=\nu-1/2$; also $c<\nu$. Its strict NPT deficit is
\begin{equation}
 \epsilon_{\rm N}=\tfrac12-(\nu-c)=c-n
 =\frac{n^2}{4(\nu-1/4+\sqrt D)(c+n)}>0.
 \label{eq:npt}
\end{equation}
The factored forms in \eqref{eq:ppt}--\eqref{eq:npt} avoid small differences of nearly equal radicals when the occupation is small. In particular $V_{\rm N}$ is an admissible covariance with a partial transpose with a negative spectral part, not an inadmissible classical covariance. No inference from Wigner positivity is used.

Apply \eqref{eq:replacement} with each of \eqref{eq:matrices}. This gives two full-field positive, normal, centered Gaussian Hadamard states. Their local marginals on the chosen canonical modes coincide as entire Gaussian densities (or equivalently on all local mode Weyls), not merely at sampled variances. Equations \eqref{eq:stressmoments} and \eqref{eq:energy} imply the exact stress and mean-energy equalities claimed in Theorem~\ref{thm:main}.

\paragraph{Global parity.} Centered Gaussian characteristic functions are invariant under field sign reversal, so both states have the same $\mathbb Z_2$ symmetry in the neutral real-scalar representation. More strongly, the parity expectation of a finite centered Gaussian density of covariance $V$ is $1/\sqrt{\det(2V)}$: Williamson diagonalization is implemented by a quadratic unitary preserving total parity, and a thermal oscillator of symplectic eigenvalue $s$ has parity expectation $1/(2s)$. Thus each two-mode density in \eqref{eq:matrices} has parity expectation $1/(4\sqrt D)$. The common complement density and the vacuum outside $\F$ are identical, and the finite metaplectic transformation preserves full Fock parity $(-1)^N$. The two global parity expectations, and hence both parity probabilities, agree. This is not a claim that either state is supported only in the even-particle eigenspace.

The construction is a global Gaussian replacement, not a production of an entangled state by independent classical displacements. On the chosen modes, local displacements and shared classical randomness cannot transform a separable state into the NPT state. The entire two-wedge states, their PPT classification, and their full energy laws are not identified with the two-mode reductions.

\section{One common locally even binary record}
Fix $\lambda=\nu^{-1/2}$, using only the known design parameters, and use $j_{v_i}$ from \eqref{eq:labels}. At each station the bounded binary effects are
\begin{equation}
 F_{i,\pm}=\tfrac12(\one\pm\cos(\lambda P_i)).
 \label{eq:effects}
\end{equation}
These effects are locally parity-even. The field-level Ramsey realization uses a controlled smoothly smeared Weyl source and a qubit phase measurement, with a locally calibrated scalar time-ordering phase (the free-field commutator is central). This specifies the effects, not a proof of a symmetry-conserving apparatus Hamiltonian or a bound on apparatus work. The sources have the fixed finite supports established above, and the two effects commute by spacelike separation. Multiply the two signs in their common future and record the single probability of a positive product, using every trial. There is no postselection or unrestricted joint field measurement.

For centered Gaussian states with common local variance $\nu$ and cross covariance $C_P=\omega(P_RP_L)$, the joint characteristic function and the commuting cosine identity give
\begin{equation}
 p(C_P)=\tfrac12+\tfrac12 e^{-\lambda^2\nu}\cosh(\lambda^2 C_P).
 \label{eq:prob}
\end{equation}
Indeed the positive-product effect is $(\one+\cos(\lambda P_R)\cos(\lambda P_L))/2$, and the cosine product is half the sum of cosines of the sum and difference. The two candidates have $C_P=0$ and $C_P=-c$, respectively. Their exact common-protocol probabilities are
\[
 p_{\rm P}=\tfrac12+\tfrac1{2e},\qquad
 p_{\rm N}=\tfrac12+\tfrac1{2e}\cosh(c/\nu).
\]
In particular both lie in $[0,1]$ since $0<c/\nu<1$. The gap is
\begin{equation}
 \begin{split}
 G:=p_{\rm N}-p_{\rm P}&=\frac{\cosh(c/\nu)-1}{2e}
 \ge\frac{c^2}{4e\nu^2}\\
 &>\frac1{4e}\left(\frac{n_*}{1/2+n_*}\right)^2>0,
 \end{split}
 \label{eq:gap}
\end{equation}
using $c>n>n_*$ and \eqref{eq:occupation}. For a quantitative low-energy choice put $x=\Ecap/m$, $a=\sum_i(\alpha_i+\beta_i)/m$ and $b=4L(2)/m$. Since each term in $L$ has inverse power at least two, $L(k)/m\le b/k^2$. For $0<x\le1$ choose $k=\lceil 2+ \sqrt{2b/x}\rceil$. This satisfies \eqref{eq:carrier} strictly and $k\le (3+\sqrt{2b})/\sqrt{x}$. Hence $n_*\ge x/(2ak)\ge t x^{3/2}$ with $t=1/[2a(3+\sqrt{2b})]$. Monotonicity in \eqref{eq:gap} gives
\[
 G>\frac{t^2 x^3}{4e(1/2+t)^2}.
\]
This is an achievable lower bound for this carrier choice. Optimality is open.

A per-hypothesis absolute probability error less than $G/2$ preserves the separation. With $N_{\rm tr}$ independent trials, the midpoint test has one-sided error at most $\exp(-N_{\rm tr}G^2/2)$ by the elementary bounded-variable concentration inequality. This is a comparison of the two prescribed hypotheses whose PPT classes were established independently; it is not a universal entanglement test against all unknown Gaussian states with matched marginals, nor a minimax sampling result. The one extra Weyl record is not itself a finite polynomial stress moment. Equations \eqref{eq:canonical}, \eqref{eq:replacement}, \eqref{eq:stressmoments}, \eqref{eq:occupation}, \eqref{eq:ppt}, \eqref{eq:npt}, and \eqref{eq:gap} complete the proof of Theorem~\ref{thm:main}.

\section{Classical-covariance control}
For comparison, a rank-one construction uses the same geometry and stress smears but not the new canonical labels. It illustrates why a cross-window gap by itself does not certify a change of entanglement class. For this control let
\[
 \chi(\mathbf q)=S\!\left(\frac{1/4-|\mathbf q|^2}{3/16}\right),
 \quad U_i(0,\mathbf x')=\rho_i^{-1}\chi(\mathbf q)\psi_i(\mu_i,q_2),
 \quad \partial_{t'}U_i=0\quad(t'=0).
\]
After solving and boosting, $U_i=\rho_i^{-1}\psi_i(\mu_i,q_2)$ throughout $D_i$ by finite propagation, and vanishes in the opposite wedge. Thus $D_+U_i=0$ on all stress supports. These two directions span an isotropic space, not the two canonical pairs used in the theorem. The local displacement source $\mathsf P[S(24(q_0+1/6))U_i]$ switches in $-1/6<q_0<-1/8$; its spatial radius in that interval is at most $2/3$ in dimensionless rest coordinates. It is compact in the respective larger laboratory tube and has causal solution $U_i$.

For a real classical solution $U$ define its positive Minkowski energy
\[
 e[U]=\tfrac12\int_{t=0}((\partial_t U)^2+|\nabla U|^2+m^2U^2)\,\dd^3x.
\]
Write $e_i=e[U_i]>0$. These are the actual coherent displacement energies. In terms of rest integrals they are
\[
 e_i=\frac{\cosh\eta_i}{2\rho_i}\int
 (|\nabla(\chi\psi_i)|^2+\mu_i^2(\chi\psi_i)^2)\,\dd^3\mathbf q,
\]
by zero rest momentum and the Lorentz transformation of energy. Set $a_i^{\rm cl}=\sqrt{\Ecap/(2e_i)}$ and $U_\pm=a_R^{\rm cl}U_R\pm a_L^{\rm cl}U_L$. With a single standard normal random variable $Z$, form the two mixtures of coherent vector states displaced by $ZU_\pm$. The density is a positive trace-class integral of rank-one densities; its characteristic function has covariance $V_0+\ell_\pm\otimes\ell_\pm$ with $\ell_\pm(f)=\int fU_\pm$. This proves centered Gaussian positivity and Hadamard. Their stress means and symmetric second moments equal the vacuum values before averaging over $Z$, since the derivative displacement is zero on both stress neighborhoods. Disjoint data on the common Minkowski slice imply exactly $\Ecap$ for both mean energies. The transverse reflection $y\mapsto-y$ interchanges these states (the left transverse shape is odd and the right one even), commuting with $H$ and global parity. Both single entire wedge restrictions coincide between these classical-control states by their characteristic functions and normality; this stronger property is not asserted for the theorem's quantum pair.

To exhibit a finite classical-control readout, use
\begin{align*}
 B_R(q)&=\prod_{a=0}^3 b(q_a/h),\\
 B_L(q)&=b(q_0/h)b(q_1/h)b((q_2-2h)/h)b(q_3/h),\\
 I_i&=\int B_i(q)\psi_i(\mu_i,q_2)\,\dd^4q>0,
 \qquad f_i(X)=\rho_i^{-3}B_i(q)/I_i.
\end{align*}
The labels have compact support in $D_i$ and $|q_0|\le h$; the left samples $q_2\in[h,3h]$. Thus $\int f_i U_j=\delta_{ij}$. Write $V_{ij}=V_0(E_cf_i,E_cf_j)$, $U=V_{RR}+V_{LL}$, $C_0=V_{RL}$. At spacelike separation of invariant length $s>0$, the vacuum Wightman kernel is $mK_1(ms)/(4\pi^2s)>0$, where $K_1$ is the modified Bessel function. The two nonnegative compact smears therefore give $C_0>0$ without treating the wedge vacuum as a product. In these opposite wedge charts the separation is exactly
\[
 s^2=r_R^2+r_L^2+2r_Rr_L\cosh(\eta(X)+\eta(Y))
 +|\mathbf x_{\perp,R}-\mathbf x_{\perp,L}|^2.
\]
For a common positive fixed strength $\lambda_{\rm cl}$, the same even cosine sign-product measurement with $\phi(f_i)$ gives the difference
\begin{align*}
 p_+-p_-={}&\exp\!\left[-\frac{\lambda_{\rm cl}^2}{2}
 (U+(a_R^{\rm cl})^2+(a_L^{\rm cl})^2)\right]\\
 &\times\sinh(\lambda_{\rm cl}^2 C_0)
 \sinh(\lambda_{\rm cl}^2 a_R^{\rm cl}a_L^{\rm cl})>0.
\end{align*}
This exact expression follows by adding the classical rank-one covariance to the vacuum covariance in the two commuting Weyl labels. The sign sensitivity uses the unchanged finite-window vacuum cross covariance. The added covariance is generated by shared classical randomness, not by a new quantum-entanglement resource. The boost factors in the energy and the separation above are genuine finite-window kinematics, but not a mechanism unique to a horizon. The purpose of the symplectic and energy analysis in the theorem is precisely to go beyond this classical-control distinction.

\section{Scope, relation to earlier work, and reproducibility}
The partial-transpose criterion, finite symplectic subsystem construction, normal finite-mode Gaussian transformations, and stress Wick contractions are established tools \cite{Simon,WernerWolf,Shale,PhillipsHu}. The finite-mode and Rindler discussion in Agull\'o et al.~\cite{Agullo2023} concerns entanglement in a given vacuum, including the whole-wedge support limit of the Rindler plane-wave example. Related analyses of vacuum wavepackets \cite{Kattemolle}, accelerated localized Gaussian states \cite{Ahmadi}, and multimode vacuum entanglement \cite{Agullo2025} emphasize the distinction between localized modes and regional entanglement. Gaussian partner-mode and symplectic projection methods are also discussed in Refs.~\cite{Partners,Overlap}. Our question is not the entanglement of the vacuum or a change of observer's mode representation, but the compatibility of opposite two-mode PPT classes with identical finite derivative stress data, identical local mode marginals, and an exactly common physical energy. The mathematical content is the conjunction of the explicit compact symplectic kernel, full-field normal extension, and energy-weighted complement estimate. Neither the oscillator PPT calculation alone nor a bare Rindler squeezing argument yields that conjunction. These comparisons use targeted primary sources (some only at abstract or introduction level); no exhaustive priority search or claim of priority is made.

The quantifier order matters. For each specified positive $\Ecap$ the stress apparatus is fixed, the finite carrier is selected by \eqref{eq:carrier}, the new canonical labels are fixed identically for both candidates, and the probe strength is selected before observations. The support geometry and readout time interval are unchanged from the classical control, but the spatial readout profiles are different. The gap need not have a positive cap-independent lower bound. True compact labels have unbounded Fourier tails; finite carrier does not mean finite spectral support. The energy constraint is on the mean input-field Minkowski energy, not the energy in every run, a fixed source bandwidth, total preparation work, or an implementation using independent local operations. The stated local-evenness concerns the effects. The full-field Gaussian extension is a mathematical state preparation specification, not a demonstrated laboratory implementation.

The proof uses the canonical null stress and these local windows; it does not establish equality of every stress component, of improved stress tensors, or of all wedge observables. The PPT claims concern exactly two canonical modes, not the wedge algebras. The argument does not establish a new Unruh effect, a horizon-exclusive phenomenon, or a universal entanglement witness from a single binary probability. The construction relies on local Klein--Gordon propagation and disjoint Cauchy supports.

\paragraph{Recomputation.} All inputs are given in the text: $m>0$, $\Ecap>0$, the fixed geometry and explicit smooth bump functions. To reproduce the analytic certificate, compute or bound the compact derivative integrals in \eqref{eq:profile} and \eqref{eq:bounds}, retaining a strict positive lower bound for $J_i$. Select an integer by \eqref{eq:carrier}. The exact quantities $\mathcal A,\mathcal B,E_\perp$ are ordinary and energy-weighted Gram integrals of the four vectors in \eqref{eq:ab}; for $E_\perp$ expand the finite-rank expression \eqref{eq:eperp} and apply Parseval. The finite boosts act on the positive-energy mass shell. Then use \eqref{eq:occupation}, \eqref{eq:parameters}, \eqref{eq:ppt}, \eqref{eq:npt}, and \eqref{eq:gap}. The bounds include the full Fourier tails; no numerical quadrature or cap-specific numerical prediction is claimed here. The analytic strict inequalities suffice for existence. For numerical design, errors in the compact and mass-shell integrals would need to be certified, for example using integration by parts in the smooth compact data to bound the remaining tails. No external data or computation is required for the proof.

\section*{Declarations}
\noindent\textbf{Funding.} No external funding.\\
\textbf{Conflicts of interest.} The author declares no conflicts of interest.\\
\textbf{Data availability.} All constructions and proofs are in the article. No external dataset was used.\\
\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}